\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Sampling Without Replacement in Lean 4:\\
Hypergeometric MGF Dominance, Chernoff Tails, and Bias Controls\\
for Committee Selection}
\author{Ryan Williams\\
Sovereign Mohawk Proto LLC, Seattle, Washington, USA\\
ORCID: 0009-0005-1126-7004\\
Email: \texttt{r.williamspbg@gmail.com}\\
GitHub: \texttt{rwilliamspbg-ops}}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
A companion note \cite{hexagon1} showed that a deterministic
hierarchical Multi-Krum credited-weight guard does not compose, and
repaired it probabilistically under an i.i.d.\ Bernoulli model of
Byzantine committee membership. Real committees are not drawn with
replacement: they are subsets. This sequel formalizes the
sampling-without-replacement model in Lean~4. For a uniformly drawn
$c$-subset of an $N$-population containing $K$ Byzantine members, the
hypergeometric mass function is defined by counting, sums to one
(\texttt{sum\_hypergeometricProb}), and its moment generating
function is dominated by the binomial MGF with the same mean
$p=K/N$: $\sum_i z^i\Pr[X=i]\le(1-p+pz)^c$ for rational $z\ge1$
(\texttt{hypergeometricMGF\_le}). The Chernoff tail bound
$\Pr[X\ge k]\le(1-p+pz)^c/z^k$ follows
(\texttt{hypergeometricTail\_le\_chernoff}), and discharges the
per-committee tail hypothesis of a $T$-committee union bound, so the
tail is derived rather than supplied
(\texttt{hypergeometric\_biased\_union\_bound}). Machine-checked
controls show the i.i.d.\ substitution is threshold-dependent, not
uniformly conservative: at $N=10$, $K=4$, $c=5$, $p=2/5$ the exact
tail $\Pr[X\ge3]=11/42$ is below the i.i.d.\ tail $992/3125$, while
$\Pr[X\ge2]=31/42$ is above the i.i.d.\ tail $2072/3125$; and a
positive assignment bias breaks the unbiased Chernoff bound. The
Byzantine set is fixed before the draw. A post-hoc adversary who
chooses the Byzantine set after seeing the committee succeeds with
probability one, and no link from this model to any deployed sampler,
VRF, or committee-election mechanism is formalized or claimed.
\end{abstract}

\medskip
\noindent\textbf{Artifacts and overlap disclosure.} Lean sources are
included in the \texttt{anc/} directory of the submission archive and
are available in the public repository at commit
\texttt{f82edc86a26ccbbb77a1bfb029ad7ea514854934} \cite{smp-repo}.
This is a sequel to \cite{hexagon1}: that note's hypergeometric
section stated the MGF dominance, tail bound, and union-bound
instantiation proved here. This note gives the full proof account,
the counting model, the threshold-dependence and bias controls, and
the claim boundary; it does not repeat the Bernoulli deployment-scale
computation of \cite{hexagon1}. Companion notes treat a vacuous
Groth16 soundness assumption \cite{hexagon2} and exact Gaussian
R\'enyi divergence \cite{hexagon3}. No other prior version of this
note has been published.

\section{Introduction: the sampler the repair actually needs}

Committee-based Byzantine tolerance \cite{blanchard2017,krum} rests
on a sampling statement: a randomly chosen committee contains few
Byzantine members with high probability. Two different probability
models are routinely conflated in that statement. In the
\emph{i.i.d.\ model}, each committee seat is independently Byzantine
with probability $p$, and the count is binomial. In the
\emph{without-replacement model}, the Byzantine set is a fixed
$K$-subset of an $N$-population, the committee is a uniformly drawn
$c$-subset, and the count is hypergeometric
\cite{hoeffding1963,chvatal1979}. The second model is the one a
finite deployed population actually induces, if assignment is uniform
at all.

Our companion note \cite{hexagon1} proved its probabilistic repair in
the i.i.d.\ model and flagged the substitution explicitly. This note
closes that gap at the model level: the hypergeometric mass function
is defined by counting, its MGF is dominated by the binomial MGF with
the same mean, the Chernoff tail follows, and the union bound over
$T$ committees consumes the derived tail instead of a named input.
Equally important are the negative controls: replacing the
hypergeometric tail by the i.i.d.\ tail is not uniformly safe, and
assignment bias breaks the unbiased bound. Both are machine-checked
statements, not caveats.

Everything is exact rational arithmetic in Lean~4 with Mathlib
\cite{lean4,mathlib}; probabilities are elements of $\mathbb{Q}$, and
no floating-point or measure-theoretic machinery is needed. The
cited modules contain no \texttt{sorry}, \texttt{admit}, declared
axiom, or \texttt{native\_decide}; compilation is via the repository
CI and was not independently re-run for this note.

\section{The counting model}

Fix naturals $N,K,c$ with $K\le N$ and $c\le N$. The number of
$c$-subsets containing exactly $k$ of the $K$ marked (Byzantine)
elements is $\binom{K}{k}\binom{N-K}{c-k}$, and
\[
\texttt{hypergeometricProb}\ N\ K\ c\ k
=\frac{\binom{K}{k}\binom{N-K}{c-k}}{\binom{N}{c}}\in\mathbb{Q}.
\]
The probability is \emph{defined} as count over uniform draw; nothing
is supplied as a named tail estimate.

\begin{theorem}[\texttt{sum\_hypergeometricCount},
\texttt{sum\_hypergeometricProb}]
For $K\le N$,
$\sum_{k=0}^{c}\binom{K}{k}\binom{N-K}{c-k}=\binom{N}{c}$
(Vandermonde), and for additionally $c\le N$ the mass function sums
to $1$.
\end{theorem}

The tail $\texttt{hypergeometricTail}\ N\ K\ c\ t
=\sum_{k\ge t}\texttt{hypergeometricProb}\ N\ K\ c\ k$ satisfies the
expected sanity properties, each proved: it is at most $1$
(\texttt{hypergeometricTail\_le\_one}), antitone in the threshold
(\texttt{hypergeometricTail\_anti}), and equal to $1$ at threshold
$0$ (\texttt{hypergeometricTail\_zero}).

\section{MGF dominance: the $t=z-1$ basis}

The binomial MGF collapses exactly by the binomial theorem. The
hypergeometric MGF does not collapse; it is \emph{dominated}. The
classical result is Hoeffding's \cite{hoeffding1963}; the formal
content here is a term-wise comparison in the basis $t=z-1\ge0$,
where both sides are polynomials with non-negative coefficients.

\begin{theorem}[\texttt{hypergeometricMGF\_le}]
For rational $z\ge1$, $K\le N$, $c\le N$, $0<N$, with $p=K/N$,
\[
\sum_{i=0}^{c} z^i\,\texttt{hypergeometricProb}\ N\ K\ c\ i
\;\le\;(1-p+pz)^c .
\]
\end{theorem}

The proof has three load-bearing steps, each a named lemma.
First, a Vandermonde reindexing
(\texttt{sum\_choose\_mul\_choose}, \texttt{hypergeometric\_mgf\_expand})
expands the left side in powers of $t=z-1$ with coefficients
$\binom{K}{j}\binom{N-j}{c-j}/\binom{N}{c}$. Second, the
falling-factorial inequality
(\texttt{descFactorial\_mul\_pow\_le})
$K^{\underline{j}}N^j\le K^j N^{\underline{j}}$ --- each factor
$(K-m)N\le K(N-m)$ because $m(N-K)\ge0$ --- gives the binomial form
\texttt{choose\_mul\_pow\_le} and the cleared term-wise bound
\texttt{choose\_term\_le}:
$\binom{K}{j}\binom{N-j}{c-j}N^j\le\binom{c}{j}K^j\binom{N}{c}$.
Third, the right side expands by \texttt{add\_pow} in the same basis
with coefficients $\binom{c}{j}(K/N)^j$, and the two sides compare
term by term. No convexity, coupling, or stochastic-order machinery
is invoked; the inequality is elementary once the basis is chosen.

\section{The Chernoff tail and the union bound}

\begin{theorem}[\texttt{hypergeometricTail\_le\_chernoff}]
For rational $z\ge1$, $K\le N$, $c\le N$, $0<N$, $p=K/N$,
\[
\texttt{hypergeometricTail}\ N\ K\ c\ k
\;\le\;\frac{(1-p+pz)^c}{z^k}.
\]
\end{theorem}

Weighted extension ($z^k\le z^i$ for $i\ge k$) bounds
$z^k\Pr[X\ge k]$ by the MGF sum, Theorem~2 bounds that by
$(1-p+pz)^c$, and division by $z^k$ finishes. This is the same
Chernoff form as the i.i.d.\ bound of \cite{hexagon1}, now derived
for the without-replacement draw rather than assumed for it.

The point of deriving the tail is what it discharges. The
$T$-committee union bound \texttt{biased\_union\_bound} takes a
per-committee tail function and a hypothesis bounding it by a
bias-inflated Chernoff bound. Instantiating the tail with
\texttt{hypergeometricTail} and the hypothesis with Theorem~3 gives
\texttt{hypergeometric\_biased\_union\_bound}:
\[
1-\prod_{i<T}\bigl(1-\texttt{hypergeometricTail}\ N\ K\ c\ k\bigr)
\;\le\;T\cdot\texttt{chernoffBoundZ}\ c\ k\ (K/N)\ z ,
\]
at zero bias. The per-committee tail is no longer a free variable in
the without-replacement model. A concrete instance is pinned:
at $N=10$, $K=4$, $c=5$, $k=3$, $z=2$ the bound is
$(7/5)^5/8\approx0.672$, above the exact tail $11/42\approx0.262$
and below $1$ (\texttt{hypergeometricTail\_concrete\_chernoff\_simplified})
--- non-vacuous, and visibly lossy, as Chernoff bounds at small
parameters are.

\section{Controls: where the i.i.d.\ substitution and zero bias fail}

\paragraph{Threshold dependence.}
At the control triple $N=10$, $K=4$, $c=5$ with $p=K/N=2/5$, exact
rational values are pinned for both models
(\texttt{hypergeometricTail\_10\_4\_5\_3\_value},
\texttt{hypergeometricTail\_10\_4\_5\_2\_value},
\texttt{iidCommitteeTail\_5\_3\_value},
\texttt{iidCommitteeTail\_5\_2\_value}):

\begin{center}
\begin{tabular}{lccc}
\toprule
Threshold & Hypergeometric & i.i.d.\ binomial & Direction\\
\midrule
$\Pr[X\ge3]$ & $11/42\approx0.262$ & $992/3125\approx0.317$ &
i.i.d.\ overstates\\
$\Pr[X\ge2]$ & $31/42\approx0.738$ & $2072/3125\approx0.663$ &
i.i.d.\ understates\\
$\Pr[X=3]$ & $5/21\approx0.238$ & $144/625=0.230$ &
i.i.d.\ understates\\
\bottomrule
\end{tabular}
\end{center}

The comparisons are theorems
(\texttt{hypergeometricTail\_iid\_overstates\_tail\_3},
\texttt{hypergeometricTail\_iid\_understates\_tail\_2},
\texttt{hypergeometric\_iid\_understates}). The lesson is precise:
``the i.i.d.\ model is conservative'' and ``the i.i.d.\ model is
optimistic'' are both false as global claims. Any use of an i.i.d.\
bound for a without-replacement draw must be justified threshold by
threshold --- or, as here, replaced by the derived hypergeometric
bound, whose MGF dominance (Theorem~2) is exactly the statement that
the binomial \emph{Chernoff form} remains valid even though the
binomial \emph{tail} does not dominate.

\paragraph{Bias.}
Assignment bias is an explicit hypothesis, and it is load-bearing.
Positive bias degrades the Chernoff bound monotonically
(\texttt{chernoffBoundZ\_mono\_bias}); using the unbiased rate when
the true rate is higher can understate the tail
(\texttt{bias\_breaks\_unbiased\_chernoff\_bound}: the binomial tail
at rate $3/5$ exceeds the Chernoff bound computed at rate $1/10$);
dropping the per-committee bound hypothesis makes the union-bound
conclusion false (\texttt{biased\_union\_bound\_requires\_tail\_bound});
and negative bias reverses the monotonicity
(\texttt{chernoff\_bound\_negative\_bias\_control}). The union bound
of Section~4 is instantiated at zero bias; a biased sampler needs
the bias term carried, not assumed away.

\section{Claim boundary}

\begin{itemize}
\item \textbf{Fixed pre-draw Byzantine set.} All bounds assume the
$K$ Byzantine members are fixed before the uniform draw. A post-hoc
adversary who sees the drawn committee and then chooses the Byzantine
set succeeds with probability $1$ (formalized in the repository's
\texttt{CommitteeSamplingModel.lean}, cited here as a boundary, not
reproved). Adaptive corruption during the draw, grinding, and a
Byzantine orchestrator are unformalized.
\item \textbf{No sampler link.} Nothing here formalizes a VRF, a
committee-election mechanism, or the probability mass function of any
deployed assignment procedure. The repository audit records that the
prototype's Go committee assignment is a deterministic seeded shuffle
used only by tests; this note does not change that status and claims
no deployed-parameter instantiation. In particular, the
deployment-scale parameters of \cite{hexagon1} must not be reused as
a hypergeometric population.
\item \textbf{Model, not system.} These are exact statements about a
counting model. They do not prove Byzantine safety of any protocol,
selection safety of Multi-Krum, or security of the surrounding
federated-learning prototype, whose claim boundary is stated in
\texttt{CLAIM\_BOUNDARY\_V1.md} (included in \texttt{anc/}).
\item \textbf{Zero-bias instantiation.} The union bound is
instantiated at $\varepsilon=0$; biased assignment is handled only by
the explicit bias hypothesis and its controls.
\end{itemize}

\section{Methodology and AI provenance}

This work was developed by the author with AI assistance (Muse
tooling in the author's workflow) for code review, claim checking,
and manuscript preparation. Theorem names and statements were checked
against the Lean~4 sources at the cited commit; the author
understands the statements, proofs, and limitations claimed and
takes responsibility for the submission. Compilation evidence is the
repository CI; no independent re-build is claimed for this note.

\end{document}